\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsfonts,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{xcolor}
\usepackage[tracking=false]{microtype}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0,0,.7}
\newcommand{\darkblue}{\color{darkblue}}
\newcommand{\defn}[1]{\emph{\darkblue #1}}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
  pdfauthor={Igor Pak and Daniel Soskin},
  pdftitle={Counterexamples to log-concavity for CSM classes of Schubert cells and varieties}}
\makeatletter
\def\th@plain{\thm@notefont{}\itshape}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\numberwithin{equation}{section}
\def\cc{\mathbb C}
\def\pp{\mathbb P}
\def\zz{\mathbb Z}
\def\ts{\hskip.03cm}
\def\.{\hskip.06cm}
\def\nin{\noindent}
\def\id{\mathrm{id}}
\def\SM{c_{\mathrm{SM}}}
\DeclareMathOperator{\Fl}{Fl}
\title[Log-concavity for CSM classes of Schubert cells and varieties]
{Counterexamples to log-concavity for CSM classes\\ of Schubert cells and varieties}
\author{Igor Pak}
\author[\ts Daniel Soskin]{Daniel Soskin}
\date{January 4, 2027}

\begin{document}
\begin{abstract}
We sum the Schubert coefficients of a Chern--Schwartz--MacPherson
class by dimension.  In type~A, Aluffi, Mihalcea, Sch\"urmann and Su
conjectured that these sums form a log-concave sequence for every
Schubert variety.  Mihalcea conjectured the same for Schubert cells.
The variety of lines in hyperplanes in~$\cc^n$ disproves the first
conjecture for every~$n\ge4$.  A Schubert cell in the complete flag
variety of~$\cc^8$ and its closure disprove both conjectures.
\end{abstract}
\maketitle
\vskip-1.5cm

\section{Introduction}

Let $V=\cc^n$ with standard basis $e_1,\ldots,e_n$.
For $0<d_1<\cdots<d_s<n$, the \defn{flag variety} $M=\Fl(d_1,\ldots,d_s;n)$
parametrizes chains $V_1\subset\cdots\subset V_s\subset V$ with
$\dim V_i=d_i$.  These are the flag varieties of \defn{type~A}.
The invertible upper triangular matrices act on $M$ with finitely
many orbits, called \defn{Schubert cells}.  Their closures are the
\defn{Schubert varieties}.  The fundamental classes $[Y]$ of these varieties
form a basis of the integral homology $H_*(M,\zz)$~\cite[\S\S1.2--1.3]{Bri05}.  All dimensions are complex.

For a locally closed subvariety $X\subseteq M$, the
\defn{Chern--Schwartz--MacPherson class} (CSM class) $\SM(X)$
is the image of the indicator function of $X$ under MacPherson's
transformation~\cite{Mac74}.  This class is additive on disjoint unions.
For smooth closed~$X$, it equals $c(TX)\cap[X]$ in $M$, where $c(TX)$
is the total Chern class of the tangent bundle of~$X$.  Write
\[
 \SM(X)\,=\,\sum_Y b_Y(X)\.[Y],\qquad
 h_k(X)\,=\,\sum_{\dim Y=k} b_Y(X),\qquad
 H_X(t)\,=\,\sum_{k=0}^{\dim X}h_k(X)\,t^k,
\]
where $Y$ ranges over the Schubert varieties in~$M$.
Following~\cite[\S8.3]{AMSS24}, we call $H_X(t)$ the
\defn{$H$-polynomial} of $\SM(X)$.  It is \defn{log-concave} if
\begin{equation}\label{eq:lc}
 h_k(X)^2\ \ge\ h_{k-1}(X)\,h_{k+1}(X)
 \qquad (1\le k<\dim X).
\end{equation}
Aluffi, Mihalcea, Sch\"urmann and Su~\cite[Conjecture~4\ts(b)]{AMSS24}
conjectured~\eqref{eq:lc} for every Schubert variety~$X$.
Mihalcea~\cite[final slide, part~(1)]{Mih24} conjectured the same
for every Schubert cell.  For a discussion of the two polynomials,
see Mihalcea and Singh~\cite[p.~572]{MS23}.

\smallskip
\begin{thm}\label{th:inc}
For $n\ge4$, let $I_n=\Fl(1,n-1;n)$ be the variety of pairs $(L,K)$
of a line and a hyperplane in~$\cc^n$ with $L\subset K$.  Then
\[
 h_{n-1}(I_n)^2\ <\ h_{n-2}(I_n)\,h_n(I_n).
\]
\end{thm}

\smallskip
Here $I_n$ itself is a Schubert variety, since it is the closure of its
dense cell.  For example,
\[
 H_{I_4}(t)\,=\,12+36t+46t^2+16t^3+6t^4+t^5,\qquad
 16^2\,=\,256\,<\,276\,=\,46\cdot6.
\]
In Theorem~\ref{th:full} we show that~\eqref{eq:lc} fails for a Schubert cell in $\Fl(1,\ldots,7;8)$ and for its closure.

\section{The incidence variety}

\subsection{The three coefficients}
Let $V^*$ be the dual of $V$ and $\pp(V)$ the space of lines in $V$.
Writing $L=\cc v$ and $K=\ker\varphi$ identifies $I_n$ with the smooth
hypersurface $\varphi(v)=0$ of bidegree $(1,1)$ in $\pp(V)\times\pp(V^*)$.
Let $x,y$ denote the two hyperplane classes and their restrictions.
By the Euler sequences and the normal sequence
(see also~\cite[Prop.~6]{KT09}),
\begin{equation}\label{eq:chern}
 \dim I_n\,=\,2n-3,\qquad c(TI_n)\,=\,C_n(x,y)
 \,:=\,\frac{(1+x)^n(1+y)^n}{1+x+y}\,.
\end{equation}
Write $h_k=h_k(I_n)$ and let $A_j$ be the coefficient of $z^j$ in the
formal series $C_n(z,z)=(1+z)^{2n}/(1+2z)$.

\smallskip
\begin{lemma}\label{lem:middle}
For every $n\ge4$, we have
\[
 h_n\,=\,A_{n-3},\qquad h_{n-1}\,=\,A_{n-2},\qquad
 h_{n-2}\,=\,2A_{n-1}-2.
\]
\end{lemma}

\begin{proof}
Let $F_i=\langle e_1,\ldots,e_i\rangle$ for $1\le i\le n$ and $F_0=0$.
For $a,b\ge0$ with $m=a+b\le n-1$, represent $x^ay^b\cap[I_n]$
by imposing $L\subseteq F_{n-a}$ and $F_b\subseteq K$.  Writing
$v=\sum_i v_i e_i$ and $\varphi_i=\varphi(e_i)$ gives the hypersurface
\[
 \sum_{i=b+1}^{n-a} v_i\varphi_i\,=\,0\qquad\text{in}\quad
 \pp^{n-a-1}\times\pp^{n-b-1}
\]
of the expected dimension $2n-3-m$.  For $m\le n-2$ the form has rank
at least two, hence is irreducible.  This gives one Schubert variety
with multiplicity one, see~\cite[Ex.~1.2.3\ts(5)]{Bri05} and~\cite[\S2.2.1]{Xu24}.

For $m=n-1$ the equation is $v_{b+1}\varphi_{b+1}=0$.
If $a,b>0$, we obtain two distinct Schubert varieties, each with multiplicity
one.  If $a=0$ or $b=0$, one projective factor is a point, so its sole
coordinate cannot vanish and only one component remains.

Thus setting $x=y=z$ in the series in~\eqref{eq:chern} gives $h_{2n-3-m}=A_m$ for $m\le n-2$.
For $m=n-1$ each mixed monomial
counts twice.  Each pure power has coefficient $1$ since
$C_n(x,0)=C_n(0,x)=(1+x)^{n-1}$.
Hence $h_{n-2}=2A_{n-1}-2$.
\end{proof}

\smallskip
\nin For $n=4$ we have $(A_0,A_1,A_2,A_3)=(1,6,16,24)$,
giving $(h_5,h_4,h_3,h_2)=(1,6,16,46)$.
The Schubert point and both Schubert curves have degree one with respect
to $x+y$, since each curve is a line in one factor times a point in the other.
As $I_4$ has class $x+y$ in the product, $h_k$ for $k=0,1$ is the
coefficient of $x^3y^3$ in $(x+y)^{k+1}C_4(x,y)$.
This gives $h_0=6+6=12$ and $h_1=4+2\cdot14+4=36$.

\subsection{Proof of Theorem~\ref{th:inc}}
Let $a=A_{n-3}$, $b=A_{n-2}$ and $c=A_{n-1}$.  The geometric sum
\[
 \frac{(1+z)^{2n}-z^{2n}}{1+2z}
 \,=\,\sum_{p=0}^{n-1} z^{2n-2-2p}(1+z)^{2p}
\]
gives $c=\sum_{p=0}^{n-1}\binom{2p}{n-1}$ and $b=\sum_{p=0}^{n-1}\binom{2p}{n}>0$,
with $\binom ij=0$ for $j>i$.  Hence
\begin{equation}\label{eq:bound}
 (n-1)c-nb\,=\,2\sum_{p=0}^{n-1}(n-1-p)\binom{2p}{n-1}
 \ \ge\ 2\binom{2n-4}{n-1}\ \ge\ n-1,
\end{equation}
where we kept the term $p=n-2$ and used $2n-4\ge n$.
Comparing coefficients in $(1+2z)C_n(z,z)=(1+z)^{2n}$ gives
$b+2a=\binom{2n}{n-2}$ and $c+2b=\binom{2n}{n-1}$.  Taking the ratio yields
\[
 2\bigl((n+2)a-(n-2)b\bigr)\,=\,(n-1)c-nb\,>\,0.
\]
Thus $a>\frac{n-2}{n+2}b$, while~\eqref{eq:bound} gives
$c-1\ge\frac{n}{n-1}b$.  For $n\ge5$, Lemma~\ref{lem:middle} gives
\[
 h_n h_{n-2}\,=\,2a(c-1)
 \ >\ \frac{2n(n-2)}{(n-1)(n+2)}\,b^2
 \ >\ b^2\,=\,h_{n-1}^2,
\]
since $n(n-5)+2>0$.  For $n=4$ we already have $16^2<46\cdot6$.\hfill$\square$

\section{A Schubert cell and its closure}

In the \defn{complete flag variety} $\Fl(1,2,\ldots,n-1;n)$, the
cells are indexed by permutations $v$ of $1,\ldots,n$, written as
$v(1)\cdots v(n)$.  Write $U_v$
for the cell containing the flag with $i$-dimensional subspace
$\langle e_{v(1)},\ldots,e_{v(i)}\rangle$, and let $X_v=\overline{U_v}$.
Both have dimension $\ell(v)$, the number of \defn{inversions},
i.e., pairs $p<q$ with $v(p)>v(q)$~\cite[\S1.2]{Bri05}.

\smallskip
\begin{thm}\label{th:full}
Let $w=67854123$.  In $\Fl(1,\ldots,7;8)$ we have
\[
\begin{aligned}
 h_{20}(U_w)^2\,&=\,98^2\,=\,9\,604
 \ <\ 10\,998\,=\,13\cdot846\,=\,h_{21}(U_w)\,h_{19}(U_w),\\
 h_{20}(X_w)^2\,&=\,231^2\,=\,53\,361
 \ <\ 53\,720\,=\,20\cdot2686\,=\,h_{21}(X_w)\,h_{19}(X_w).
\end{aligned}
\]
\end{thm}

\smallskip
\subsection{Bruhat order}
Write $v\le u$ when $X_v\subseteq X_u$.
Thus $X_w$ is the disjoint union of the cells $U_v$ with $v\le w$.
Since $\ell(w)=22$ and $\SM(U_v)$ has no terms above dimension
$\ell(v)$, only the following sets of indices can contribute in
dimensions $19$ through~$22$.
\[
 L_j\,=\,\{v\le w\,:\,\ell(v)=22-j\},\qquad 0\le j\le3.
\]

Let $u(p,q)$ denote $u$ with entries in positions $p,q$ interchanged.
Write $D(u)$ for the set of pairs $p<q$ for which
$\ell(u(p,q))=\ell(u)-1$.  These are precisely the inversions with
no $p<k<q$ satisfying $u(q)<u(k)<u(p)$.  Such swaps give all
immediate predecessors of $u$ in the Bruhat order~\cite[Lemma~2.1.4]{BB05}.
Consequently,
\[
 L_0\,=\,\{w\},\qquad
 L_{j+1}\,=\,\{v(p,q)\,:\,v\in L_j,\ (p,q)\in D(v)\}
 \qquad (0\le j<3).
\]
In particular, $D(w)$ consists of $(1,4),(2,4),(3,4),(4,5),(5,6),(5,7),(5,8)$,
giving $|L_1|=7$.

\subsection{The recurrence}
Write $[u]=[X_u]$.  For $1\le i<n$, let $\eta_i$ be the function
on $\{1,\ldots,n\}$ with values $1,-1$ at $i,i+1$, respectively,
and zero elsewhere.  With $r=u(i,i+1)$, define the linear operator
$T_i$ on the Schubert basis by
\[
 T_i[u]\,=\,
 \begin{cases}
 -[u],&\ell(r)<\ell(u),\\[2pt]
 [r]+[u]+\displaystyle\sum_{\substack{(p,q)\in D(r)\\(p,q)\ne(i,i+1)}}
 \bigl(\eta_i(p)-\eta_i(q)\bigr)\,[r(p,q)],&\ell(r)>\ell(u).
 \end{cases}
\]
Aluffi and Mihalcea~\cite[Cor.~4.2 and Prop.~4.3]{AM16} give
$\SM(U_{u(i,i+1)})=T_i(\SM(U_u))$.
To compute $\SM(U_v)$, sort $v$ by repeatedly swapping the leftmost
adjacent inversion, recording its first position $i$ at each step.
Each swap removes one inversion.  Starting with the point class
$[\id]$ of the identity permutation, apply the operators $T_i$
in reverse order of the recorded positions.

For $v\in L_j$, after $d$ steps there are $22-j-d$ steps left.
Each step raises dimension by at most one.  We can therefore discard
$[u]$ whenever $\ell(u)+22-j-d<19$.

\subsection{Proof of Theorem~\ref{th:full}}
Applying the recurrence to each $v\in L_j$ and summing gives the following table.  The entry in row $j$ and column $k$ is $\sum_{v\in L_j}h_k(U_v)$.
\[
\begin{array}{c|r|rrrr}
 j & |L_j| & k=22 & k=21 & k=20 & k=19 \\\hline
 0 &  1 & 1 & 13 & 98 & 846\\
 1 &  7 & 0 &  7 &106 &1218\\
 2 & 27 & 0 &  0 & 27 & 542\\
 3 & 80 & 0 &  0 &  0 &  80\\\hline
 \text{Total}&115&1&20&231&2686
\end{array}
\]
The first row gives the four leading coefficients of $H_{U_w}(t)$.
By additivity, the last row gives those of $H_{X_w}(t)$.
This proves both inequalities.\hfill$\square$

\medskip
\subsection*{Remark}
For a Schubert cell $U$, all $b_Y(U)$ are nonnegative~\cite[Cor.~1.4]{AMSS23}.
For $0\le k\le\dim U$, the $k$-dimensional component of $\SM(U)$
is represented by a nonempty irreducible subvariety.
Huh~\cite[Thm.~2]{Huh16} proved this for Grassmannians, i.e.,
$\Fl(d;n)$, and Liu, Sheshmani and Yau~\cite[Thm.~1.2]{LSY26}
proved it in general.  Since this subvariety has positive degree,
some $b_Y(U)$ with $\dim Y=k$ is positive.  Thus $h_k(U)>0$,
and by additivity $h_k(\overline U)>0$ as well.

The \defn{unimodality} conjectures for Schubert
varieties~\cite[Conjecture~4\ts(a)]{AMSS24} and
cells~\cite[final slide, part~(1)]{Mih24} assert that the coefficients
first weakly increase and then weakly decrease.  Our examples leave
this question open.  Indeed, for $w$ as in Theorem~\ref{th:full},
applying the recurrence in all dimensions to all $17\,304$ cells of $X_w$
gives two unimodal sequences.  The peak occurs at $k=9$ for $U_w$
and $k=8$ for $X_w$.  In each case~\eqref{eq:lc} fails only at $k=20$.

\bigskip
{\color{blue}
\subsection*{AI disclaimer}
Other than this disclaimer, the authors made no other edits.
To be clear, the authors made no mathematical contribution
to the paper, made no effort to check the validity of
the results, and take no credit for obtaining them.\par}
\end{document}